\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip22\p@}{}{}
\makeatother
\usepackage{lmodern,amssymb,mathtools,booktabs,tabularx,array,enumitem,needspace,microtype,tikz,xurl}
\usepackage[textwidth=157mm,textheight=239mm,centering]{geometry}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{173B59}
\definecolor{sea}{HTML}{00726B}
\definecolor{rust}{HTML}{A13B1D}
\definecolor{mist}{HTML}{E8F3F4}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,linktoc=all,bookmarksnumbered=true]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\result}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resultproof}[1]{\hyperref[#1]{\textit{proof}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\panel}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\figcap}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent\small\textsc{Figure \thefigure.} #2\par}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\circum}{circ}
\DeclareMathOperator{\tw}{tw}

\newcommand{\slTwo}{\mathfrak{sl}_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathcal P}

\newcommand{\ee}{\mathrm e}

\title[Fixed circumference and unbounded Casimir degree]{Fixed circumference and unbounded\\ primitive Casimir degree}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Fixed circumference and unbounded primitive Casimir degree},pdfsubject={Fixed circumference and unbounded Casimir degree},pdfkeywords={Fixed circumference and unbounded Casimir degree}}
\begin{document}
\begin{abstract}
We disprove the circumference conjectures of Lando and of Lando and Yang. For every $k\ge2$ we construct bipartite intersection graphs of chord diagrams with vertex connectivity $k$, circumference $4k$ and treewidth at most $k+1$ whose primitive $\mathfrak{sl}_2$ weights have unbounded Casimir degree. Seven chords suffice to violate both bounds. An eleven-chord example remains connected after deletion of any one vertex. The general construction reduces the primitive projection to a sum over partitions of $k$ distinguished chords.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\par\removelastskip
\endgroup
\smallskip
\begin{center}
\textsc{Table of results}\par\smallskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.264\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}@{}}
\toprule
\panel{Hypotheses}&\panel{Conclusion}&\panel{Result / proof}\\
\midrule
$k\ge2$, circumference $4k$ & Unbounded degree at connectivity $k$ & \result{thm:main}{Thm.}, \resultproof{pr:main}\\
Two roots and $m\ge2$ stars & Circumference eight and degree $m+2$ & \result{thm:two-root}{Thm.}, \resultproof{sec:two-root-proof}\\
Arbitrary root and star sizes & A finite formula for the primitive weight & \result{thm:exact}{Thm.}\\
Connected cactus graphs & Degree from the individual cycle lengths & \result{cor:cactus}{Cor.}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}
\medskip
\noindent\begin{minipage}{\linewidth}\centering

\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (3.45,3.92) {\panel{Eleven chords, one longest cycle}};
\node at (11.1,3.92) {\panel{What the projection retains}};
\coordinate (R1) at (.45,2.15);
\coordinate (R2) at (6.45,2.15);
\foreach \i/\y in {1/3.34,2/2.15,3/.96}{
 \coordinate (b\i) at (2,\y);
 \coordinate (d\i) at (4.9,\y);
 \coordinate (a\i) at (3.45,\y);
 \ifnum\i=2
   \draw[ink!52] (R1)--(b2) (R2)--(d2);
   \draw[ink!52] (R1) to[bend left=15] (d2) (R2) to[bend left=15] (b2);
 \else
   \foreach \r in {1,2} \foreach \t in {b,d} \draw[ink!42] (R\r)--(\t\i);
 \fi
 \draw[ink!60] (b\i)--(a\i)--(d\i);
}
\draw[sea,line width=2pt] (R1)--(b1)--(a1)--(d1)--(R2)--(d3)--(a3)--(b3)--cycle;
\draw[rust,thick,dashed] (b2)--(d2);
\foreach \i in {1,2,3}{
 \foreach \u in {b,d} \draw[ink,fill=white,thick] (\u\i) circle(2.9pt);
 \node[circle,draw=ink,fill=white,inner sep=1.5pt] at (a\i) {$a_\i$};
}
\foreach \r in {1,2}\node[fill=ink,text=white,circle,inner sep=2pt] at (R\r) {$r_\r$};
\node at (3.45,.28) {$2$ roots $\times$ at most $4$ edges per return};
\node at (11.1,3.17) {One root block \quad $\textcolor{sea}{\frac23\,6^m}$};
\node at (11.1,2.47) {Two root blocks \quad $\textcolor{rust}{-4^m}$};
\draw[ink!40] (8.4,2.04)--(13.8,2.04);
\node at (11.1,1.53) {$[c^{m+2}]\,p=\textcolor{sea}{\frac23\,6^m}\textcolor{rust}{-4^m}$};
\node[fill=mist,rounded corners=2pt,inner sep=4pt] at (11.1,.54) {$m=3\colon\quad144-64=80$};
\end{tikzpicture}
\figcap{fig:roots}{The thick cycle uses two of the three local stars. Deleting the roots leaves disjoint stars, so extra rows never lengthen the cycle. Each extra row does raise the degree. The right panel separates the two partitions of the roots in the coefficient of the highest power.}
\end{minipage}\par\clearpage
\section{The conjectures and the counterexamples}

A chord diagram is an oriented circle with a pairing of finitely many distinct points on it. Its intersection graph has one vertex for each chord, with two vertices adjacent when the chord endpoints alternate around the circle. A graph obtained this way is a \emph{circle graph}. We use \emph{circumference} for the length of a longest simple cycle.

Let $w(D)\in\Q[c]$ be the universal $\slTwo$ weight of a chord diagram $D$, in the normalization specified in Section~\ref{sec:prelim}. Let $\pi$ be the canonical projection to primitive elements along products of positive-degree elements in the Hopf algebra of chord diagrams, and put
\[
 p(D)=w(\pi(D)).
\]
The value of $w$, and hence of $p$, depends only on the intersection graph~\cite{ChmutovLando}. We write $p(G)$ when a chord realization of $G$ is understood.

Lando's conjecture, stated as Conjecture~1 in Filippova~\cite[p.~18]{Filippova}, asserts that $\deg_c p(D)$ is at most half the circumference of the intersection graph. The more general Conjecture~7.3 of Lando and Yang~\cite[p.~16]{Yang} asserts that $\pi(D)$ can be expressed using connected Jacobi diagrams with at most that circumference many legs. Both statements apply to arbitrary chord diagrams. The two bounds are linked by the Poincar\'e--Birkhoff--Witt filtration. A term of degree $d$ requires at least $2d$ legs by Lemma~\ref{lem:legs}. The example in Figure~\ref{fig:roots} violates both bounds. The question here concerns the primitive projection of a chord diagram. Extending a weight system to all graphs is a separate problem.

\begin{theorem}\label{thm:main}
For each integer $k\ge2$ there is a sequence of chord diagrams whose intersection graphs are $k$-connected and bipartite, have circumference $4k$ and treewidth at most $k+1$, and whose primitive $\slTwo$ weights have unbounded Casimir degree. Consequently, no finite-valued function of circumference and vertex connectivity can bound primitive Casimir degree on all circle graphs, even with treewidth bounded along each sequence.
\end{theorem}

A graph is $k$-connected when deleting fewer than $k$ vertices leaves it connected. Our examples have vertex connectivity exactly $k$.

We first give an explicit 2-connected family. Take two independent vertices $r_1,r_2$. For each $1\le i\le m$, add vertices $a_i,b_i,d_i$, with edges
\begin{equation}\label{eq:two-root-edges}
 r_1b_i,\ r_1d_i,\ r_2b_i,\ r_2d_i,\ a_ib_i,\ a_id_i.
\end{equation}
There are no other edges. Denote this graph by $G_{2,2,m}$.

\begin{theorem}\label{thm:two-root}
For every $m\ge1$, $G_{2,2,m}$ is a circle graph. Its primitive weight is
\begin{equation}\label{eq:two-root-formula}
 p(G_{2,2,m})=
 \frac c2(2c-4)^m+
 \frac{c(4c-3)}6(6c-30)^m-
 c^2(4c-12)^m.
\end{equation}
For $m\ge2$ it is 2-connected, has circumference eight, and
\begin{equation}\label{eq:two-root-leading}
 \deg_c p(G_{2,2,m})=m+2,
 \qquad
 [c^{m+2}]p(G_{2,2,m})=\frac23\,6^m-4^m>0.
\end{equation}
In particular, $G_{2,2,3}$ has eleven vertices and
\begin{equation}\label{eq:eleven-polynomial}
 p(G_{2,2,3})=
 80c^5-1688c^4+10668c^3-24324c^2+13468c.
\end{equation}
\end{theorem}

The degree five in~\eqref{eq:eleven-polynomial} exceeds half the circumference, which is four. Thus a restriction to 2-connected intersection graphs would still give a false statement. 

A smaller example suffices for the unrestricted statements. The cyclic chord word
\begin{equation}\label{eq:seven-word}
 (0,1,2,3,1,4,5,6,4,0,6,5,3,2)
\end{equation}
has intersection graph consisting of two four-cycles meeting in one vertex, and
\begin{equation}\label{eq:seven-polynomial}
 p(D)=4c(c-2)^2.
\end{equation}
Its circumference is four and its primitive Casimir degree is three. Section~\ref{sec:amalgamation} proves this by a general gluing identity. 

The complete-bipartite calculations and the algebra of shares developed by Filippova, Kazarian and Zinova~\cite{Filippova,KazarianZinova} remain compatible with these examples. Our graphs have a growing number of local vertices attached to a fixed independent set. The labelled primitive projection retains contributions from those local vertices.

\section{Normalization and primitive projection}\label{sec:prelim}

Use generators $J_1,J_2,J_3$ of $\slTwo$ satisfying
\[
 [J_a,J_b]=\mathrm i\sum_d\epsilon_{abd}J_d,
 \qquad c=J_1^2+J_2^2+J_3^2.
\]
The invariant symmetric bilinear form makes these generators orthonormal. For each chord, insert one copy of the Casimir tensor
\[
 \Omega=\sum_{a=1}^3J_a\otimes J_a,
\]
and multiply the endpoint labels around the oriented circle. The resulting central element is $w(D)$. This is the usual Lie-algebra construction of a weight system~\cite{BarNatan,ChmutovVarchenko}.

In the irreducible spin-$j$ representation $V_j$, where $2j$ is a nonnegative integer, the Casimir acts by $c_j=j(j+1)$. The generators can be chosen Hermitian. Evaluating $w(D)$ in this representation gives a scalar multiple of the identity. Its normalized trace is $w(D)(c_j)$.

If $D$ has chord set $E$, write $D[S]$ for the induced subdiagram on $S\subseteq E$. Then
\begin{equation}\label{eq:primitive}
 p(D)=\sum_{\mathcal A\in\PP(E)}
 (-1)^{|\mathcal A|-1}(|\mathcal A|-1)!
 \prod_{A\in\mathcal A}w(D[A]),
\end{equation}
where $\PP(E)$ denotes the set of set partitions of $E$. In particular the projection uses all set partitions, including those that cut across graph blocks or the constructions below.

\begin{lemma}[Labelled logarithm]\label{lem:log}
Let $x_e$, $e\in E$, be commuting variables satisfying $x_e^2=0$, and set $x_S=\prod_{e\in S}x_e$. Then
\begin{equation}\label{eq:log}
 p(D)=[x_E]\log\left(\sum_{S\subseteq E}w(D[S])x_S\right).
\end{equation}
\end{lemma}
\begin{proof}
The series inside the logarithm has constant term one. In the term of logarithmic degree $t$, the coefficient of $x_E$ sums over ordered decompositions of $E$ into $t$ nonempty disjoint subsets. Every set partition with $t$ blocks has $t!$ such orders, and the logarithmic coefficient is $(-1)^{t-1}/t$. Their product is the coefficient in~\eqref{eq:primitive}.
\end{proof}

An $N$-chord weight has PBW filtration degree at most $2N$, so $w(D)$ and $p(D)$ have degree at most $N$ in $c$. Thus an identity between the polynomials follows from its validity at $c_j$ for infinitely many spins. We use this observation to obtain universal identities from finite-dimensional representations.

\begin{lemma}[Leg obstruction]\label{lem:legs}
If $p(D)$ has Casimir degree $d$, then $\pi(D)$ has no expression as a linear combination of connected Jacobi diagrams all having fewer than $2d$ legs.
\end{lemma}
\begin{proof}
The weight of a Jacobi diagram with $L$ legs belongs to the $L$th PBW filtration term. Contraction of its internal tensors leaves a product of $L$ Lie-algebra elements. The leading PBW symbol of $c^d$ is $(J_1^2+J_2^2+J_3^2)^d$ in the symmetric algebra, which is nonzero and has degree $2d$. A nonzero polynomial of Casimir degree $d$ therefore has PBW degree exactly $2d$.
\end{proof}

This proves that each violation of Lando's scalar bound below also violates the diagrammatic bound of Lando and Yang.

\section{A family with prescribed connectivity}\label{sec:graphs}

Fix positive integers $q,h,m$. Let $R=\{r_1,\ldots,r_q\}$ be an independent set. For each $1\le i\le m$, introduce a vertex $a_i$ and an independent set
\[
 B_i=\{b_{i1},\ldots,b_{ih}\}.
\]
The edges of $G_{q,h,m}$ are exactly the edges from $R\cup\{a_i\}$ to $B_i$, for $1\le i\le m$. Thus each local graph on $R\cup\{a_i\}\cup B_i$ is $K_{q+1,h}$, and different local graphs meet in the independent set $R$.

\begin{lemma}\label{lem:graph-properties}
The graph $G_{q,h,m}$ is a bipartite circle graph on $q+(h+1)m$ vertices. If $q,h\ge2$ and $m\ge q$, then
\[
 \kappa(G_{q,h,m})=\min(q,h),\quad
 \circum(G_{q,h,m})=4q,\quad
 \tau(G_{q,h,m})=q+m,\quad
 \tw(G_{q,h,m})\le q+1,
\]
where $\kappa$ is vertex connectivity and $\tau$ is minimum vertex-cover number.
\end{lemma}
\begin{proof}
A chord realization is specified by the cyclic word
\begin{align}\label{eq:general-word}
 r_1\cdots r_q\,
 &\prod_{i=1}^{m}(a_i b_{i1}\cdots b_{ih}a_i)\,
 r_q\cdots r_1\,
 \prod_{i=m}^{1}(b_{ih}\cdots b_{i1}).
\end{align}
Products here mean concatenation in the indicated order. The reversed order of the second endpoints makes all the $b$-chords pairwise nonintersecting. Each such chord crosses every $r$-chord and its own $a_i$-chord. The remaining pairs do not alternate. This gives precisely the stated graph and the bipartition
\[
 R\cup\{a_1,\ldots,a_m\},\qquad \bigcup_iB_i.
\]

Deleting all vertices of $R$ disconnects the local stars, while deleting $B_i$ isolates $a_i$. Hence connectivity is at most $\min(q,h)$. After fewer than $\min(q,h)$ deletions, some vertex of $R$ and some vertex in every $B_i$ remain. Every remaining vertex then connects to the remaining root set, proving the reverse inequality.

Every cycle uses at least one vertex of $R$, since the graph outside $R$ is a disjoint union of stars. The segment between consecutive root vertices on a simple cycle has length two or four. Hence its length is at most $4q$. When $m\ge q$ and $h\ge2$, use $q$ different local stars and two vertices from each of their $B_i$ to obtain a cycle of length $4q$.

The first part of the bipartition is a vertex cover of size $q+m$. Match each $a_i$ to one vertex of $B_i$. There are $(h-1)m\ge q$ unused vertices among the $B_i$, so match the $q$ roots to distinct unused vertices. Every vertex cover must meet these $q+m$ disjoint edges, proving equality.

For a tree decomposition, take a central bag $R$, attach a bag $R\cup\{a_i\}$ for each $i$, and attach to the latter a bag $R\cup\{a_i,b_{ij}\}$ for each $j$. These bags have size at most $q+2$ and satisfy the running-intersection condition.
\end{proof}

\section{The finite-dimensional calculation}\label{sec:transfer}

Put
\begin{equation}\label{eq:height}
 h_s=\frac{s(s+1)}2,\qquad \phi_s=c-h_s.
\end{equation}
On $\End(V_j)$ let $L_a(X)=J_aX$ and
\begin{equation}\label{eq:Phi}
 \Phi(X)=\sum_aJ_aXJ_a.
\end{equation}
Under the conjugation action,
\begin{equation}\label{eq:decomposition}
 \End(V_j)=\bigoplus_{s=0}^{2j}\mathcal H_s,
 \qquad \dim\mathcal H_s=2s+1.
\end{equation}
This is the multiplicity-free Clebsch--Gordan decomposition. Let $P_s$ be the orthogonal projection onto $\mathcal H_s$. Since
\[
 \sum_a[J_a,[J_a,X]]=2cX-2\Phi(X),
\]
the operator $\Phi$ acts on $\mathcal H_s$ by $\phi_s$.

For $t\ge0$ define the equivariant operator
\begin{equation}\label{eq:Kt}
 K_t=\sum_a L_a\Phi^tL_a.
\end{equation}
It is the operator obtained from a local chord $a_i$ and $t$ of the chords in $B_i$, with the root chords left open.

\begin{lemma}\label{lem:transition}
The eigenvalue of $K_t$ on $\mathcal H_s$ is
\begin{equation}\label{eq:K-eigen}
 k_{t,s}=\sum_{r=s-1}^{s+1}B_{s,r}(c-h_r)^t,
\end{equation}
with terms of negative index omitted, where
\begin{align}
 B_{s,s-1}&=\frac{s}{2s+1}\left(c-\frac{s^2-1}{4}\right),\label{eq:Bminus}\\
 B_{s,s}&=\frac{s(s+1)}4=\frac{h_s}{2},\label{eq:Bzero}\\
 B_{s,s+1}&=\frac{s+1}{2s+1}\left(c-\frac{s(s+2)}4\right).\label{eq:Bplus}
\end{align}
In particular,
\begin{equation}\label{eq:first-K}
 K_0=cI,\qquad K_1=(c-1)\Phi,\qquad
 K_2=(c-3)\Phi^2+\Phi+c^2I.
\end{equation}
\end{lemma}
\begin{proof}
The operators $L_a$ form a spin-one tensor operator. Consequently $P_rL_aP_s=0$ unless $|r-s|\le1$. By equivariance and multiplicity one, there are scalars $B_{s,r}$ such that
\[
 \sum_aP_sL_aP_rL_aP_s=B_{s,r}P_s.
\]
This proves the form of~\eqref{eq:K-eigen}.

The identities for $K_0$ and $K_1$ follow from $\sum_aJ_a^2=cI$ and $\Phi(J_b)=(c-1)J_b$. For $K_2$, the commutator relations give
\begin{equation}\label{eq:Phi-product}
 \Phi(J_bJ_d)=(c-2)J_bJ_d-J_dJ_b+\delta_{bd}cI.
\end{equation}
Indeed, apply $\sum_a\ad(J_a)^2$ to $J_bJ_d$ and use the product rule and the contraction identity for $\epsilon_{abd}$. Also
\[
 \sum_{b,d}J_dJ_bXJ_dJ_b=\Phi^2(X)-\Phi(X).
\]
Substituting these identities into $K_2(X)=\sum_{b,d}\Phi(J_bJ_d)XJ_dJ_b$ gives~\eqref{eq:first-K}.

For $s\ge1$, solve the three equations~\eqref{eq:K-eigen} for $t=0,1,2$, using the three distinct shifts $h_s-s$, $h_s$, $h_s+s+1$. This yields~\eqref{eq:Bminus}--\eqref{eq:Bplus}. At $s=0$ only spin one can occur after multiplication by a generator, with coefficient $c$. At $s=2j$ the upper coefficient vanishes because $c=j(j+1)$, as required by~\eqref{eq:decomposition}.
\end{proof}

We next record how a product of root generators distributes among the summands $\mathcal H_s$. Define
\begin{equation}\label{eq:A-definition}
 A_{q,s}(c_j)=\frac{1}{2j+1}
 \sum_{a_1,\ldots,a_q}
 \big\|P_s(J_{a_q}\cdots J_{a_1})\big\|_{\mathrm{HS}}^2.
\end{equation}
The empty product gives $A_{0,0}=1$.

\begin{lemma}\label{lem:A}
The quantities in~\eqref{eq:A-definition} are given by polynomials of degree at most $q$, independent of $j$, with $A_{q,s}=0$ for $s>q$. They satisfy
\begin{equation}\label{eq:A-recursion}
 A_{0,s}=\mathbf1_{s=0},\qquad
 A_{q+1,r}=\sum_{s=0}^{q}A_{q,s}B_{s,r},\qquad
 \sum_{s=0}^{q}A_{q,s}=c^q.
\end{equation}
Writing $\alpha_{q,s}=[c^q]A_{q,s}$, one has
\begin{equation}\label{eq:alpha}
 \alpha_{q,s}\ge0,\qquad
 \sum_s\alpha_{q,s}=1,\qquad
 \alpha_{q,q}=\alpha_q:=\frac{2^q(q!)^2}{(2q)!}>0.
\end{equation}
More precisely,
\begin{equation}\label{eq:A-top}
 A_{q,q}=\frac{2^q(q!)^2}{(2q)!}
 \prod_{s=0}^{q-1}\left(c-\frac{s(s+2)}4\right).
\end{equation}
\end{lemma}
\begin{proof}
On the Hilbert space $\End(V_j)$, form the positive operator
\[
 M_q=\sum_{a_1,\ldots,a_q}
 |J_{a_q}\cdots J_{a_1}\rangle\langle J_{a_q}\cdots J_{a_1}|.
\]
It is equivariant, so $M_q=\sum_s\mu_{q,s}P_s$. Its evolution is
$M_{q+1}=\sum_aL_aM_qL_a$. Taking traces on the summands and using
\[
 (2s+1)B_{s,r}=(2r+1)B_{r,s},
\]
which follows either by cyclicity of trace or directly from the displayed coefficients, gives the recurrence for $A_{q,s}$.

The recurrence gives polynomials of degree at most $q$ and support $s\le q$. The row sum $\sum_rB_{s,r}=c$ proves the sum identity. The degree-one coefficients of the off-diagonal $B_{s,r}$ are nonnegative, while the diagonal coefficient has degree zero. Induction therefore gives nonnegative $\alpha_{q,s}$. There is exactly one path from $0$ to $q$ in $q$ steps, namely the sequence of upward transitions. Multiplying its factors gives~\eqref{eq:A-top}, and then~\eqref{eq:alpha}.
\end{proof}

Figure~\ref{fig:walk} isolates the path that will give the dominant term after primitive projection.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.32cm,y=.63cm,font=\small,>=Stealth]
\foreach \x/\y in {0/0,1/1,2/0,2/2,3/1,3/3,4/0,4/2,4/4}
  \node[draw=ink,circle,fill=mist,inner sep=1.7pt] (p\x\y) at (\x,\y) {$\y$};
\foreach \a/\b in {11/20,20/31,22/31,31/40,31/42,33/42}
  \draw[ink!60,->] (p\a)--(p\b);
\foreach \a/\b/\t in {00/11/1,11/22/{2/3},22/33/{3/5},33/44/{4/7}}
  \draw[sea,->,very thick] (p\a)--node[midway,above left=-1pt,font=\footnotesize] {$\t$} (p\b);
\node[anchor=west] at (5,3.8) {\panel{Leading coefficient at spin four}};
\node[anchor=west] at (5,2.35) {$\displaystyle\alpha_{4,4}=1\cdot\frac23\cdot\frac35\cdot\frac47=\frac8{35}$};
\node[anchor=west] at (5,.65) {$h_4=10\qquad h_2=3\qquad h_0=0$};
\end{tikzpicture}
\caption{Four root multiplications. Each circle gives the spin. Only moves up or down contribute to $[c^4]A_{4,s}$. Every path except the rising one finishes at spin two or zero.}\label{fig:walk}
\end{figure}

For example,
\begin{equation}\label{eq:A2}
 (A_{2,0},A_{2,1},A_{2,2})
 =\left(\frac{c^2}{3},\frac c2,\frac{c(4c-3)}6\right).
\end{equation}
Closing the $q$ root chords after applying the $m$ commuting local operators gives the raw weight
\begin{equation}\label{eq:raw-family}
 w(G_{q,h,m})=\sum_{s=0}^{q}A_{q,s}\,k_{h,s}^{\,m}.
\end{equation}
To see the closure explicitly, fix the root labels and put $X=J_{a_q}\cdots J_{a_1}$. In the word~\eqref{eq:general-word} the two root strings then give $X^*$ and $X$. Reading from the second string outwards, each local block acts on $X$ by $K_h$: its $b$-chords wrap the current product in $\Phi^h$, and its $a$-chord puts $J_a$ on the left before and after this operation. The normalized trace is therefore $(2j+1)^{-1}\langle X,K_h^m X\rangle_{\rm HS}$. Sum over the root labels and use~\eqref{eq:A-definition}.

All identities so far hold in every sufficiently large spin representation. Both sides are polynomials in $c$, so they hold universally.

\section{The full primitive projection}\label{sec:primitive-family}

The repeated stars in Figure~\ref{fig:roots} pose a difficulty. Each can be split among many different blocks of a set partition. We first divide by the series obtained by deleting all roots. Taking the logarithm then requires only partitions of the roots, with every split of every star already counted in the quotient.

For a single local star, introduce square-zero variables $u,x_1,\ldots,x_h$, where $u$ labels $a_i$, and put $z=x_1+\cdots+x_h$. On the spin-$s$ summand the generating function for all local induced subdiagrams is
\begin{equation}\label{eq:Q}
 Q_s(u,z)=\ee^{(c-h_s)z}
       +u\sum_{r=s-1}^{s+1}B_{s,r}\ee^{(c-h_r)z}.
\end{equation}
The first term omits $a_i$, while the second includes it. Since the variables are square-zero, this notation denotes finite series. In particular
\[
 [x_1\cdots x_h]\ee^{az}=a^h.
\]
At $s=0$, formula~\eqref{eq:Q} becomes
\begin{equation}\label{eq:Q0}
 Q_0=\ee^{cz}+uc\ee^{(c-1)z}.
\end{equation}
This is precisely the generating function for the root-deleted local star.

Divide out that root-deleted contribution and write $R_s=Q_s/Q_0$. One obtains
\begin{equation}\label{eq:R}
 R_s=\ee^{-h_sz}
 \left(1+u\left\{\sum_rB_{s,r}\ee^{-(h_r-h_s)z}-c\ee^{-z}\right\}\right).
\end{equation}
The coefficient of all local labels in a product of such factors is particularly simple.

\begin{lemma}\label{lem:U}
For a tuple $\mathbf s=(s_1,\ldots,s_t)$, set $H=\sum_jh_{s_j}$. Then
\begin{align}\label{eq:U}
 U_{h,\mathbf s}(c)
 &:=[ux_1\cdots x_h]\prod_{j=1}^{t}R_{s_j}(u,z)\\
 &=\sum_{j=1}^{t}\sum_r B_{s_j,r}
       (-H+h_{s_j}-h_r)^h
       -tc(-H-1)^h.\notag
\end{align}
In particular $U_{h,\mathbf s}$ has degree at most one in $c$.
\end{lemma}
\begin{proof}
There is exactly one variable $u$ for the local chord. Multiplication of~\eqref{eq:R} therefore retains just one of the terms containing $u$. The exponential prefactors multiply to $\ee^{-Hz}$, and extracting the remaining $h$ labels gives~\eqref{eq:U}. Every $B_{s,r}$ is affine in $c$.
\end{proof}

\begin{theorem}[Root partitions]\label{thm:exact}
For $q,h,m\ge1$,
\begin{equation}\label{eq:exact}
 p(G_{q,h,m})=
 \sum_{\mathcal A\in\PP([q])}
 (-1)^{|\mathcal A|-1}(|\mathcal A|-1)!
 \sum_{\substack{0\le s_A\le |A|\\ A\in\mathcal A}}
 \left(\prod_{A\in\mathcal A}A_{|A|,s_A}\right)
 U_{h,(s_A:A\in\mathcal A)}^{\,m}.
\end{equation}
Consequently,
\begin{equation}\label{eq:degree-upper}
 \deg_c p(G_{q,h,m})\le q+m
\end{equation}
whenever the polynomial is nonzero.
\end{theorem}
\begin{proof}
Give the roots square-zero variables $y_1,\ldots,y_q$, and give each local star its own variables as above. The root-deleted generating function is
$F=\prod_{i=1}^{m}Q_0(u_i,z_i)$. For a fixed root subset $S$ of size $k$, the generating function for all local labels is
\[
 Z_k=\sum_{s=0}^{k}A_{k,s}\prod_{i=1}^{m}Q_s(u_i,z_i).
\]
The complete moment generating function is
\[
 F\left(1+\sum_{\varnothing\ne S\subseteq[q]}y_S\frac{Z_{|S|}}F\right).
\]
Its logarithm has full-root coefficient
\[
 \sum_{\mathcal A\in\PP([q])}
 (-1)^{|\mathcal A|-1}(|\mathcal A|-1)!
 \prod_{A\in\mathcal A}\frac{Z_{|A|}}F.
\]
Expand the spin sums in these factors. Each local star then contributes the coefficient $U$ from Lemma~\ref{lem:U}. The $m$ sets of local variables are disjoint, which gives its $m$th power and proves~\eqref{eq:exact} by Lemma~\ref{lem:log}.

For a partition of the roots, the coefficient product has degree at most $\sum_A|A|=q$. The factor $U^m$ has degree at most $m$. This proves~\eqref{eq:degree-upper}.
\end{proof}

The affine degree in Lemma~\ref{lem:U} is the reason that every additional local star can increase primitive degree. Primitive projection removes the root-deleted moments, but each star still contributes an affine polynomial in the Casimir. The next section identifies a term whose leading coefficient survives all the root partitions.

\section{The leading coefficient and arbitrary connectivity}\label{sec:leading}

Define polynomials $M_a(X)$ by
\begin{equation}\label{eq:M}
 M_0(X)=M_1(X)=1,\qquad
 M_a(X)=M_{a-1}(X)+2X M_{a-2}(X)\quad(a\ge2),
\end{equation}
and for $h\ge2$ put
\begin{equation}\label{eq:Psi}
 \Psi_h(X)=\sum_{a=2}^{h}\binom ha X^{h-a}\bigl(M_a(X)-1\bigr).
\end{equation}
For example,
\[
 \Psi_2(X)=2X,\qquad
 \Psi_3(X)=6X^2+4X,\qquad
 \Psi_4(X)=12X^3+20X^2+6X.
\]
Every coefficient of $M_a-1$ is nonnegative, and its constant term is zero. It follows that $\Psi_h$ has nonnegative coefficients and is strictly increasing on $X\ge0$.

\begin{lemma}\label{lem:leading-U}
For $\mathbf s=(s_1,\ldots,s_t)$ and $H=\sum_jh_{s_j}$,
\begin{equation}\label{eq:leading-U}
 [c]U_{h,\mathbf s}=(-1)^h V_h(\mathbf s),
\end{equation}
where
\begin{equation}\label{eq:V}
 V_h(\mathbf s)=
 \sum_{a=2}^{h}\binom ha H^{h-a}
 \sum_{j=1}^{t}\bigl(M_a(h_{s_j})-1\bigr).
\end{equation}
In particular,
\begin{equation}\label{eq:Vbound}
 0\le V_h(\mathbf s)\le\Psi_h(H),\qquad
 V_h((s))=\Psi_h(h_s).
\end{equation}
\end{lemma}
\begin{proof}
From~\eqref{eq:Bminus}--\eqref{eq:Bplus}, the contribution of one $s=s_j$ to $(-1)^h[c]U$ is
\[
 \frac{s}{2s+1}(H-s)^h+
 \frac{s+1}{2s+1}(H+s+1)^h-(H+1)^h.
\]
Let $X_s$ have the two values $-s$ and $s+1$ with probabilities $s/(2s+1)$ and $(s+1)/(2s+1)$. Its mean is one, and each value satisfies $X_s^2=X_s+2h_s$. Therefore $\mathbb E X_s^a=M_a(h_s)$. Expanding the preceding display around $H$ cancels the terms with exponents zero and one and gives~\eqref{eq:V}.

For any polynomial $f$ with nonnegative coefficients and zero constant term, and nonnegative $x_j$, one has $\sum_jf(x_j)\le f(\sum_jx_j)$. Apply this to $f=M_a-1$ in every term of~\eqref{eq:V}. This proves~\eqref{eq:Vbound}.
\end{proof}

Set
\begin{equation}\label{eq:Kq}
 K_q=\sum_{\mathcal A\in\PP([q])}(|\mathcal A|-1)!.
\end{equation}
For $q,h\ge2$ define
\begin{equation}\label{eq:LR}
 L_{q,h}=\Psi_h(h_q),\qquad
 R_{q,h}=\Psi_h(h_q-q+1).
\end{equation}
Both numbers are positive integers and $L_{q,h}>R_{q,h}$.

\begin{theorem}[A sufficient threshold for degree $q+m$]\label{thm:degree}
For all $q,h\ge2$ and $m\ge1$,
\begin{equation}\label{eq:error-bound}
 \left|(-1)^{hm}[c^{q+m}]p(G_{q,h,m})
       -\alpha_q L_{q,h}^{\,m}\right|
 \le (K_q-\alpha_q)R_{q,h}^{\,m},
\end{equation}
where $\alpha_q=2^q(q!)^2/(2q)!$. In particular, if
\begin{equation}\label{eq:threshold}
 \alpha_q L_{q,h}^{\,m}>(K_q-\alpha_q)R_{q,h}^{\,m},
\end{equation}
then
\[
 \deg_c p(G_{q,h,m})=q+m,
 \qquad (-1)^{hm}[c^{q+m}]p(G_{q,h,m})>0.
\]
The inequality holds for every sufficiently large $m$.
\end{theorem}
\begin{proof}
Extract the coefficient of $c^{q+m}$ in~\eqref{eq:exact}. By Lemma~\ref{lem:A} and Lemma~\ref{lem:leading-U}, after multiplying by $(-1)^{hm}$ the result is
\begin{equation}\label{eq:coefficient-sum}
 \sum_{\mathcal A\in\PP([q])}
 (-1)^{|\mathcal A|-1}(|\mathcal A|-1)!
 \sum_{(s_A)}\left(\prod_A\alpha_{|A|,s_A}\right)
 V_h((s_A))^m.
\end{equation}
The partition with one block and spin $q$ contributes $\alpha_qL_{q,h}^{m}$.

For every other term, $H=\sum_Ah_{s_A}\le h_q-q+1$. To see this, a single block with spin smaller than $q$ gives $H\le h_{q-1}=h_q-q$. For a partition with at least two blocks, $H\le\sum_Ah_{|A|}$, whose maximum occurs at block sizes $q-1$ and $1$ and equals $h_q-q+1$. Lemma~\ref{lem:leading-U} therefore bounds every other base $V_h$ by $R_{q,h}$.

All $\alpha_{k,s}$ are nonnegative and sum to one for each $k$. Consequently the sum of the absolute coefficient masses in~\eqref{eq:coefficient-sum}, before combining terms, is $K_q$. Removing the specified leading term leaves $K_q-\alpha_q$. This proves~\eqref{eq:error-bound}. The strict inequality~\eqref{eq:threshold} makes the leading coefficient nonzero. The upper bound in Theorem~\ref{thm:exact} determines the degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]\label{pr:main}
Take $q=h=k$ and let $m$ tend to infinity through integers satisfying~\eqref{eq:threshold} and $m\ge k+1$. Lemma~\ref{lem:graph-properties} gives connectivity $k$, circumference $4k$, and treewidth at most $k+1$. Theorem~\ref{thm:degree} gives degree $k+m$, which tends to infinity and exceeds $2k$. Lemma~\ref{lem:legs} gives the failure of the diagrammatic bound as well.
\end{proof}

Thus the primitive degree equals the minimum vertex-cover number for these parameters.

Table~\ref{tab:thresholds} lists parameters satisfying the integer inequality~\eqref{eq:threshold}.
\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\toprule
$k=q=h$ & $m$ & chords & connectivity & circumference & Casimir degree\\
\midrule
2&3&11&2&8&5\\
3&4&19&3&12&7\\
4&5&29&4&16&9\\
5&7&47&5&20&12\\
6&8&62&6&24&14\\
7&9&79&7&28&16\\
8&11&107&8&32&19\\
\bottomrule
\end{tabular}
\caption{Counterexamples with prescribed vertex connectivity.}\label{tab:thresholds}
\end{table}

For instance,
\[
 [c^7]p(G_{3,3,4})=1\,050\,345\,600,
\]
while the circumference of its 3-connected intersection graph is twelve. 

\section{The explicit two-root formula}\label{sec:two-root-proof}

We now prove Theorem~\ref{thm:two-root} directly from the local calculation. For $h=2$, the coefficient from Lemma~\ref{lem:U} for one spin is
\begin{equation}\label{eq:U-one-h2}
 U_{2,(s)}=h_s(2c-3h_s-1).
\end{equation}
For completeness, take local variables $u,x,y$. The coefficients of $Q_s$ are
\[
 1,\quad c\ (u),\quad \phi_s\ (x,y),\quad
 (c-1)\phi_s\ (ux,uy),\quad
 \phi_s^2\ (xy),\quad
 (c-3)\phi_s^2+\phi_s+c^2\ (uxy).
\]
Dividing by $Q_0$ gives the $uxy$ coefficient
\[
 -3\phi_s^2+(4c+1)\phi_s-c^2-c
 =h_s(2c-3h_s-1),
\]
which proves~\eqref{eq:U-one-h2} without any asymptotic step. The required values are
\begin{equation}\label{eq:U-two-h2}
 U_{2,(0)}=0,\quad
 U_{2,(1)}=2c-4,\quad
 U_{2,(2)}=6c-30,\quad
 U_{2,(1,1)}=4c-12.
\end{equation}
The last identity follows either from~\eqref{eq:U} or by multiplying the two labelled ratios.

There are two partitions of the root set of size two. The one-block partition contributes $\sum_sA_{2,s}U_{2,(s)}^m$. The partition into two singleton blocks contributes $-c^2U_{2,(1,1)}^m$. Substitution of~\eqref{eq:A2} and~\eqref{eq:U-two-h2} proves~\eqref{eq:two-root-formula}. Its coefficient of $c^{m+2}$ is $\tfrac23 6^m-4^m$, which is strictly positive for $m\ge2$. The graph assertions follow from Lemma~\ref{lem:graph-properties}.

A zero-based chord word for the eleven-chord example is
\begin{equation}\label{eq:eleven-word}
 \begin{split}
 (&0,1,2,3,4,2,5,6,7,5,8,9,10,8,1,0,\\
  &10,9,7,6,4,3).
 \end{split}
\end{equation}
Here $0,1$ are the roots. The three local vertices are $2,5,8$, and their respective neighbor pairs are $\{3,4\}$, $\{6,7\}$, and $\{9,10\}$.

\section{Vertex amalgamation and the seven-chord example}\label{sec:amalgamation}

Let $D_1,D_2$ be rooted chord diagrams with words
\[
 rU_1rV_1,\qquad rU_2rV_2,
\]
whose other labels are disjoint. Their \emph{vertex amalgamation} is the rooted diagram
\begin{equation}\label{eq:amalgamation-word}
 D_1\vee_rD_2=rU_1U_2rV_2V_1.
\end{equation}
Its intersection graph is the union of the two intersection graphs with the root vertices identified and with no additional edges.

\begin{theorem}\label{thm:amalgamation}
For rooted chord diagrams,
\begin{equation}\label{eq:amalgamation}
 w(D_1\vee_rD_2)=\frac{w(D_1)w(D_2)}c,
 \qquad
 p(D_1\vee_rD_2)=\frac{p(D_1)p(D_2)}c.
\end{equation}
The quotients are polynomials.
\end{theorem}
\begin{proof}
Work first in $V_j$ with $j>0$. Contracting all chords other than the root gives an equivariant operator $T_D$ on $\End(V_j)$, obtained by putting its argument between the words $U$ and $V$. It acts by a scalar $t_D$ on the unique spin-one summand containing the $J_a$. Closing the root gives $w(D)(c_j)=c_jt_D$. The gluing~\eqref{eq:amalgamation-word} composes the two operators, so $t_{D_1\vee D_2}=t_{D_1}t_{D_2}$. This proves the first identity at infinitely many Casimir values and hence as a polynomial identity. Every nonempty diagram has weight zero at $c=0$, by the trivial representation.

To prove the primitive identity, introduce square-zero variables for the nonroot chords of $D_i$ and write
\[
 F_i=\sum_Sw(D_i[S])x_S,\qquad
 A_i=\sum_Sw(D_i[S\cup\{r\}])x_S.
\]
The complete generating function is $F_i+x_rA_i$, whose logarithm is $\log F_i+x_rA_i/F_i$. For the glued diagram, deletion of the root gives a product, so $F=F_1F_2$. The raw identity, applied to every root-containing induced subdiagram, gives $A=A_1A_2/c$. Therefore
\[
 A/F=\frac1c(A_1/F_1)(A_2/F_2).
\]
The two sets of nonroot variables are disjoint. Their full coefficient factors, and Lemma~\ref{lem:log} proves the second identity. Divisibility by $c$ also follows directly from~\eqref{eq:primitive}.
\end{proof}

For the four-cycle,
\begin{equation}\label{eq:C4}
 w(C_4)=c^4-4c^3+8c^2-4c,
 \qquad p(C_4)=2c(c-2).
\end{equation}
These formulas follow from the preceding transfer calculation with $(q,h,m)=(1,2,1)$, and agree with the complete-bipartite calculations in~\cite{Filippova}. Applying Theorem~\ref{thm:amalgamation} to $m$ four-cycles gives
\begin{equation}\label{eq:bouquet}
 p(G_{1,2,m})=2^mc(c-2)^m.
\end{equation}
The word~\eqref{eq:seven-word} is the case $m=2$.

One can also glue the four-cycles in a chain, using opposite vertices of each square as consecutive articulation vertices. This gives circle graphs of circumference four, treewidth two, and maximum degree four, still with the value~\eqref{eq:bouquet}. Thus degree is unbounded even when all three of those graph parameters are fixed. The higher-connectivity examples in Theorem~\ref{thm:main} provide a different restriction, with bounded circumference and treewidth but growing maximum degree.

\section{Cycles and cactus graphs}\label{sec:cactus}

A cactus graph is a graph in which every edge lies in at most one simple cycle. The vertex-amalgamation formula gives a complete primitive-degree calculation for connected cactus graphs once cycles are known.

\begin{proposition}\label{prop:cycle}
Let $\ell\ge3$, and write $c=j(j+1)$. Then
\begin{equation}\label{eq:cycle-raw}
 w(C_\ell)=(c-1)^\ell+
 \frac{(2j+3)j^\ell+(2j-1)(-j-1)^\ell}{2j+1},
\end{equation}
and
\begin{equation}\label{eq:cycle-primitive}
 p(C_\ell)=
 \frac{(2j+3)j^\ell+(2j-1)(-j-1)^\ell}{2j+1}
 +(-1)^\ell(1-\ell c).
\end{equation}
The expressions are polynomials in $c$, and
\begin{equation}\label{eq:cycle-degree}
 \deg_c p(C_\ell)=\lfloor\ell/2\rfloor.
\end{equation}
\end{proposition}
\begin{proof}
A cyclic word for $C_\ell$ is
\[
 0,\ell-1,1,0,2,1,3,2,\ldots,\ell-1,\ell-2.
\]
On $\C^3\otimes V_j$, form the operator matrix $T_{ab}=J_bJ_a$. The trace of $T^\ell$ divided by $2j+1$ is the chord contraction for this word. Write $A_{ab}=J_aJ_b$. For $j\ge1$, the map $v\mapsto(J_av)_a$ intertwines spin $j$ with $V_1\otimes V_j$ and has squared norm multiplier $c$. Thus the image of $A$ is the spin-$j$ summand, where it acts by $c$, and it is zero on the other two summands of $V_1\otimes V_j$. The difference $T-A$ is the spin coupling $\sum_a S_a\otimes J_a$. On the summands of spins $j+1,j,j-1$ this coupling has eigenvalues $j,-1,-j-1$, respectively. Thus $T$ has eigenvalues $j,c-1,-j-1$, with multiplicities $2j+3,2j+1,2j-1$. Taking its trace proves~\eqref{eq:cycle-raw} for $j\ge1$ and hence universally.

Every proper connected induced subgraph of $C_\ell$ is a path. A tree on $a$ vertices has raw weight $c(c-1)^{a-1}$ and primitive weight $(-1)^{a-1}c$, by the leaf identity or Theorem~\ref{thm:amalgamation} applied to edges. A disconnected diagram has zero primitive weight since its moment series factors over components by the intersection-graph theorem and concatenation. The cumulant recurrence obtained by fixing one distinguished vertex therefore gives
\[
 p(C_\ell)=w(C_\ell)-c^2\sum_{a=1}^{\ell-1}
             a(-1)^{a-1}(c-1)^{\ell-a-1}.
\]
There are exactly $a$ proper induced paths of size $a$ containing the distinguished vertex. The complementary induced graph is also a path. The finite sum, multiplied by $c^2$, equals
$(c-1)^\ell+(-1)^\ell(\ell c-1)$, proving~\eqref{eq:cycle-primitive}.

The rational expression in $j$ is invariant under $j\mapsto-j-1$ and its numerator is divisible by $2j+1$, so it is a polynomial in $j(j+1)$. For $\ell=2r\ge4$, its leading term is $2c^r$. For $\ell=2r+1\ge5$, its leading term is $-(2r-1)c^r$. These follow by expanding the two numerator terms at large $j$. The $j^{2r+1}$ terms cancel in the odd case. The added linear term does not change these degrees. For $\ell=3$, the formula gives $p(C_3)=2c$ directly.
\end{proof}

\begin{corollary}\label{cor:cactus}
Every cactus graph is a circle graph. If a connected cactus graph has $b$ bridge blocks and $s$ cycle blocks of lengths $\ell_1,\ldots,\ell_s$, then
\begin{equation}\label{eq:cactus}
 p(G)=(-1)^b c^{1-s}\prod_{i=1}^{s}p(C_{\ell_i}),
 \qquad
 \deg_c p(G)=1+\sum_{i=1}^{s}
              \left(\left\lfloor\frac{\ell_i}{2}\right\rfloor-1\right).
\end{equation}
The isolated one-vertex graph has primitive weight $c$.
\end{corollary}
\begin{proof}
Edges and cycles have chord realizations. A connected cactus is obtained by successive vertex amalgamations of its bridge and cycle blocks, so~\eqref{eq:amalgamation-word} gives a realization. Each bridge block has primitive weight $-c$. Apply Theorem~\ref{thm:amalgamation} once for every joining of blocks. The degree formula follows from Proposition~\ref{prop:cycle}. None of its factors is zero. Disconnected cactus graphs are realized by concatenating the realizations of their components.
\end{proof}

This formula exhibits precisely how primitive degree accumulates at articulation vertices. The examples in Sections~\ref{sec:graphs}--\ref{sec:leading} show that a bounded circumference also fails to control this accumulation when all articulation vertices are removed.

\section{Direct contraction of the two witnesses}\label{sec:verification}

A second calculation evaluates the Casimir tensor directly on every induced subdiagram of~\eqref{eq:seven-word} and~\eqref{eq:eleven-word}. It does not use vertex amalgamation, the operators $K_t$, or formula~\eqref{eq:exact}.

For highest weight $l=2j$, use the basis $v_0,\ldots,v_l$ and integer matrices
\[
 Ev_a=a\,v_{a-1},\qquad
 Fv_a=(l-a)v_{a+1},\qquad
 Hv_a=(l-2a)v_a.
\]
The tensor and Casimir are
\[
 \Omega=\frac14(2E\otimes F+2F\otimes E+H\otimes H),
 \qquad c_l=\frac{l(l+2)}4.
\]
For each retained chord, sum the three tensor terms, multiply the endpoint operators in order, and read the $v_0$ diagonal entry. Centrality permits use of this one diagonal entry. For a retained chord set $S$, the resulting numerator $W_l(S)$ has common denominator $4^{|S|}$.

The primitive numerator is then computed by the recurrence
\begin{equation}\label{eq:direct-recurrence}
 P_l(S)=W_l(S)-
 \sum_{\substack{A\subsetneq S\\a\in A}}
 P_l(A)W_l(S\setminus A),
\end{equation}
where $a$ is any fixed element of $S$. Products have the same denominator $4^{|S|}$. This follows by grouping the moment expansion by the block containing $a$.

The seven-chord polynomial is reconstructed from $l=0,\ldots,7$. The eleven-chord polynomial is reconstructed from $l=0,\ldots,11$. Since the respective a priori Casimir degree bounds are seven and eleven, these values determine the two polynomials uniquely. The latter computation uses every induced subdiagram, so it also checks that the primitive projection is the full one in~\eqref{eq:primitive}.

\begin{table}[ht]
\centering
\begin{tabular}{rrr}
\toprule
$l$ & $c_l$ & $p(G_{2,2,3})(c_l)$\\
\midrule
0&$0$&$0$\\
1&$3/4$&$25869/64$\\
2&$2$&$-9464$\\
3&$15/4$&$-221655/64$\\
4&$6$&$-56136$\\
5&$35/4$&$-24909395/64$\\
6&$12$&$-2544$\\
7&$63/4$&$609342489/64$\\
8&$20$&$61803760$\\
9&$99/4$&$16431235821/64$\\
10&$30$&$843268440$\\
11&$143/4$&$151757998249/64$\\
\bottomrule
\end{tabular}
\caption{Values determining the eleven-chord primitive polynomial.}\label{tab:direct}
\end{table}

The direct values agree with the universal polynomials computed using the finite recurrence~\eqref{eq:A-recursion} and the complete root-partition formula~\eqref{eq:exact}. The all-size theorems are proved in Sections~\ref{sec:primitive-family} and~\ref{sec:leading}.

\section{The largest degree at fixed connectivity}
Each new star with $h=k$ costs $k+1$ chords and increases degree by one once \eqref{eq:threshold} holds. Put $M_k(n)$ equal to the largest primitive Casimir degree among bipartite circle graphs on at most $n$ vertices with connectivity at least $k$ and circumference at most $4k$.
\begin{question}
For each fixed $k\ge2$, what is $\limsup_{n\to\infty}M_k(n)/n$?
\end{question}
Theorem~\ref{thm:degree} gives a lower bound of $1/(k+1)$. The calculation controls the number of root blocks, but an arbitrary circle graph need not separate into stars after deleting $k$ roots.

\end{document}